\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf,tableposition=top,skip=8pt]{caption}
\usepackage{cite}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue!70!black,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}

\hypersetup{
  pdftitle={Practical Preimage Attacks on Step-Reduced and Padded MD4 up to 45 of 48 Steps},
  pdfauthor={Nikolaos Ioannidis},
  pdfsubject={Cryptanalysis of Step-Reduced MD4},
  pdfkeywords={Cryptanalysis, Preimage attacks, MD4, Step-reduced hash functions, Meet-in-the-middle, Parallel-prefix borrow filtering}
}

\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\rotl}{\operatorname{rotl}}
\newcommand{\rotr}{\operatorname{rotr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\IF}{\operatorname{IF}}
\newcommand{\MAJ}{\operatorname{MAJ}}
\newcommand{\XOR}{\operatorname{XOR}}
\newcommand{\hex}[1]{{\normalfont\texttt{#1}}}

\title{\textbf{Practical Preimage Attacks on Step-Reduced and Padded MD4 up to 45 of 48 Steps}}

\author{Nikolaos Ioannidis\\
{\small Independent Researcher (ORCID: \href{https://orcid.org/0009-0003-3351-6222}{\texttt{0009-0003-3351-6222}})}\\
{\small \href{mailto:ni@aimbit.de}{\texttt{ni@aimbit.de}}}}

\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present practical preimage attacks under the standard RFC~1320 initialization vector on step-reduced MD4 up to 45 of 48 steps, covering both the raw compression function and full Merkle--Damg\aa rd padded messages. Previous practical attacks combined Dobbertin's Round-2 register pinning with SAT solvers, reaching 39 steps of the unpadded compression function via CDCL ($\approx 8$~h in De et al., SAT 2007; 65--75\% solve rate in Semenov et al., LMCS 2020) and 40--43 steps via Cube-and-Conquer SAT (15.8--135.6~h per target on 12 CPU cores in Zaikin, IJCAI 2022 / JAIR 2024). At 39 steps, we first replace SAT solving with a branchless parallel-prefix borrow filter (expected $2^{31.0}$ compression equivalents, $100\%$ empirical recovery, $O(1)$ memory). We then move all register pins out of Round~2 and into three columns of Round~1, leaving the single unpinned message column at the very end of Round~3 (steps 44--47). This alignment replaces multi-hour Cube-and-Conquer searches at 40--43 steps with a seconds-scale $O(1)$-memory algebraic loop, pushes unpadded compression inversion to 44 steps ($2^{30.71}$ expected equivalents, $1.42$~s median), and yields a zero-cross-term meet-in-the-middle attack at 45 steps ($2^{32.31}$ amortized single-pass equivalents; $2^{34.39}$ prefix-sliced on a laptop CPU). Adapting the Round-1 pins to enforce strict RFC~1320 length padding yields the first practical full-hash preimage attacks at 40 steps (single-block, 55 bytes, $2^{37.08}$ expected equivalents) and 45 steps (two-block, 119 bytes, $2^{33.49}$ amortized single-pass equivalents; $2^{36.60}$ prefix-sliced on a laptop CPU), recovering preimages for arbitrary 128-bit targets in seconds to minutes on a laptop CPU (all expected complexity exponents assume the standard uniform closing-residual heuristic). Because the 46th step (0-indexed step~45) introduces a second unpinned column word into Round~3, these constructions stop at 45 steps and do not affect the theoretical preimage security of full 48-step MD4.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Rivest's MD4 message-digest algorithm~\cite{rfc1320} follows the Merkle--Damg\aa rd paradigm~\cite{merkle1989,damgard1989}, compressing 512-bit message blocks $(M_0,\dots,M_{15})$ through 48 steps in three 16-step rounds. Although full 48-step MD4 collision resistance was broken by Dobbertin~\cite{dobbertin1996md4} and reduced to hand-computable effort by Wang et al.~\cite{wang2005md4}, preimage attacks on full MD4 remain strictly theoretical. Leurent~\cite[Section~3.2]{leurent2008md4} gave the first full-MD4 preimage attack in $2^{102}$ compression calls, Aoki and Sasaki~\cite[Table~1]{aoki2008sac} gave a $2^{107}$ one-block attack, Guo et al.~\cite[Table~1]{guo2010asiacrypt} lowered full padded MD4 preimages to $2^{99.7}$, and Zhong and Lai~\cite{zhong2010md4} reached $2^{94.98}$ ($2^{95}$ in the abstract) on one-block MD4.

Because complexities of $2^{95}$--$2^{102}$ remain far out of practical reach, a parallel line of work studies \emph{practical} preimage recovery on step-reduced MD4: given an arbitrary 128-bit target $T$ under the standard RFC~1320 initialization vector $IV_{\mathrm{std}}$, find an explicit preimage on commodity hardware. In 1998, Dobbertin~\cite{dobbertin1998md4} inverted the first two rounds (32 steps) of MD4 in $\approx 2^{32}$ operations by pinning twelve Round-2 chaining registers to a constant so that most majority gates collapse. Following Mironov and Zhang~\cite{mironov2006sat}, De, Kumarasubramanian, and Venkatesan~\cite{de2007sat} encoded modified Dobbertin Round-2 pinning into CNF and inverted 39-step MD4 compression in roughly 8 hours per target via MiniSAT. Gribanova and Semenov~\cite{gribanova2018mipro} and Semenov et al.~\cite[Section~5.2.2, Table~8]{semenov2020lmcs} later optimized Round-2 relaxation templates for 39-step MD4 compression, achieving 65\% ($12\text{ s}$ mean, $\le 80\text{ s}$ max) and 75\% ($46\text{ s}$ mean, $\le 250\text{ s}$ max) solve rates across 500 random targets, and Gribanova and Semenov~\cite{gribanova2019pct} estimated parallel guess-and-determine complexity for 40-step MD4. Subsequently, Zaikin~\cite[Section~6, Table~1]{zaikin2022ijcai} and~\cite[Sections~6--7, Tables~5 and~8]{zaikin2024jair} broke the 39-step ceiling via Cube-and-Conquer SAT with gradually relaxed Dobbertin constraints, achieving the first practical inversions of 40-, 41-, 42-, and 43-step unpadded MD4 compression across four target hashes ($0^{128}$, $1^{128}$, a symmetric literature digest, and a random digest) in 15.8--135.6~h (40 steps), 17.4--45.2~h (41 steps), 22.5--68.3~h (42 steps), and 17.2--51.4~h (43 steps) on 12 CPU cores (conquer phase). Follow-up SAT studies inverted a weakened 44-step variant~\cite{zaikin2024pdm} and refined 44-step Dobbertin-constraint runtime estimates~\cite{kochemazov2025pdm}, leaving unweakened 44-step compression and all RFC~1320 padded step-reduced variants open. (For comparison, parameterized Cube-and-Conquer SAT inversion of MD5 compression recently reached 29 of 64 steps on a 180-core cluster~\cite{zaikin2026constraints}.)

\paragraph{Why Round-2 pinning slows past 39 steps---and how Round-1 column alignment reaches 45 steps.}
In Dobbertin's Round-2 subspace, pinning twelve registers fixes nine of the sixteen message words. Round-3 steps 36, 37, and 38 happen to read three of those fixed words and invert deterministically backward from the target (hereafter ``peeling'' backward), whereas step~39 (the 40th step) reads an unfixed word ($M_{14}$) and couples Round~3 into the Round-2 core. While Zaikin's Cube-and-Conquer relaxations~\cite{zaikin2022ijcai,zaikin2024jair} successfully bridged steps 40--43 in tens of hours on 12 cores, Round-2 SAT search had not yet inverted unweakened 44-step MD4~\cite{zaikin2024pdm,kochemazov2025pdm}, and all prior practical attacks remained restricted to the unpadded compression function.

Partitioning the sixteen message words into four stride-4 columns $\mathrm{Col.\ }c := \{M_c,\allowbreak M_{c+4},\allowbreak M_{c+8},\allowbreak M_{c+12}\}$ ($c \in \{0,1,2,3\}$) exposes a cleaner alignment: Round~3 processes the columns one by one in the order $\mathrm{Col.\ }0,\allowbreak \mathrm{Col.\ }2,\allowbreak \mathrm{Col.\ }1,\allowbreak \mathrm{Col.\ }3$, placing Column~3 at the very end of MD4 (steps 44--47). By moving all register pins out of Round~2 and into Columns~0, 1, and~2 of Round~1, every message word read across steps 32--43 becomes fixed, replacing hours-long SAT searches at 39--43 steps with seconds-scale $O(1)$-memory algebraic loops, pushing practical unpadded compression inversion from 43 to 44--45 steps, and unlocking the first practical full RFC~1320 length-padded preimages at 40 and 45 steps.

\begin{table}[!t]
\centering
\caption{Practical step-reduced MD4 preimage attacks under $IV_{\mathrm{std}}$ and measured wall-clock runtimes across five pre-committed targets $T^{(0)}\dots T^{(4)}$ on an Apple M1 Max CPU (8 threads). ``no-FF'' and ``DM'' denote compression without and with Davies--Meyer feed-forward. Zaikin's 40--43-step rows~\cite[Tables~5 and~8]{zaikin2024jair} (extending~\cite[Table~1]{zaikin2022ijcai}) report cumulative conquer-phase wall-clock times on 12 CPU cores across four targets ($0^{128}$, $1^{128}$, symmetric, random). ``Work'' gives heuristic $N$-step compression equivalents ($^{\mathrm{a}}$amortized single-pass $S=1$ MITM work per expected solution; see Remarks~\ref{rem:n45-cost} and~\ref{rem:pad45-cost} for geometric outer-round restart bounds and prefix-sliced laptop work: $2^{34.39}$ at $S=8$ / $9.9$~GB RSS for 45-step compression, and $2^{35.92}$ / $2^{36.60}$ at $S=16$ / $5.0$~GB RSS for 44- and 45-step padded). Theorem~\ref{thm:n44} runs the identical $<18$-step-equivalent inner loop for $N \in \{40,\dots,44\}$.}
\label{tab:main}
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\textwidth}{@{}@{\extracolsep{\fill}}llrrrcrr@{}}
\toprule
\textbf{Setting / Ref.} & \textbf{Method} & \textbf{Steps} & \textbf{Work} & \textbf{Mem.} & \textbf{Solved} & \textbf{Median} & \textbf{Min--Max} \\
\midrule
1-blk unpad~\cite{dobbertin1998md4} & Round-2 pins & 32/48 & $\approx 2^{32}$ & $O(1)$ & --- & --- & --- \\
1-blk unpad~\cite{de2007sat}        & Pins + MiniSAT & 39/48 & --- & --- & --- & $\approx 8\text{ h}$ & --- \\
1-blk unpad~\cite{semenov2020lmcs} (tpl.\ 1) & Metaheur.\ + SAT & 39/48 & --- & --- & 65\% & 12 s mean & $\le 80$ s \\
1-blk unpad~\cite{semenov2020lmcs} (tpl.\ 2) & Metaheur.\ + SAT & 39/48 & --- & --- & 75\% & 46 s mean & $\le 250$ s \\
1-blk unpad~\cite{zaikin2022ijcai,zaikin2024jair} & C\&C SAT (12 cores) & 40/48 & --- & --- & 4/4 & 47.4 h & 15.8--135.6 h \\
1-blk unpad~\cite{zaikin2022ijcai,zaikin2024jair} & C\&C SAT (12 cores) & 41/48 & --- & --- & 4/4 & 36.0 h & 17.4--45.2 h \\
1-blk unpad~\cite{zaikin2022ijcai,zaikin2024jair} & C\&C SAT (12 cores) & 42/48 & --- & --- & 4/4 & 35.8 h & 22.5--68.3 h \\
1-blk unpad~\cite{zaikin2022ijcai,zaikin2024jair} & C\&C SAT (12 cores) & 43/48 & --- & --- & 4/4 & 42.1 h & 17.2--51.4 h \\
\midrule
1-blk unpad, no-FF (Thm.~\ref{thm:n39}) & Kogge--Stone borrow & 39/48 & $2^{31.00}$ & $<1\text{ KB}$ & 5/5 & 2.63 s & 0.48--5.47 s \\
1-blk unpad, no-FF (Thm.~\ref{thm:n44}) & 11-pin R1 loop & 41/48 & $2^{30.81}$ & $<1\text{ KB}$ & 5/5 & 1.59 s & 0.17--3.86 s \\
1-blk unpad, no-FF (Thm.~\ref{thm:n44}) & 11-pin R1 loop & 42/48 & $2^{30.78}$ & $<1\text{ KB}$ & 5/5 & 1.96 s & 0.74--7.45 s \\
1-blk unpad, no-FF (Thm.~\ref{thm:n44}) & 11-pin R1 loop & 43/48 & $2^{30.74}$ & $<1\text{ KB}$ & 5/5 & 3.82 s & 2.02--12.88 s \\
1-blk unpad, no-FF (Thm.~\ref{thm:n44}) & 11-pin R1 loop & \textbf{44/48} & $2^{30.71}$ & $<1\text{ KB}$ & \textbf{5/5} & \textbf{1.42 s} & 0.12--3.73 s \\
1-blk unpad, DM (Thm.~\ref{thm:n44})    & 11-pin R1 loop & \textbf{44/48} & $2^{30.71}$ & $<1\text{ KB}$ & \textbf{5/5} & \textbf{2.99 s} & 0.72--17.78 s \\
1-blk unpad, no-FF (Thm.~\ref{thm:n45}) & Step-28 MITM & \textbf{45/48} & $2^{32.31\,\mathrm{a}}$ & $9.9\text{ GB}$ & \textbf{5/5} & \textbf{104.48 s} & 68.99--411.06 s \\
\midrule
1-blk pad, 55 B (Thm.~\ref{thm:pad40}) & 5-step R1 loop & \textbf{40/48} & $2^{37.08}$ & $<1\text{ KB}$ & \textbf{5/5} & \textbf{142.49 s} & 11.49--297.78 s \\
2-blk pad, 119 B (Rem.~\ref{rem:pad45-cost}) & MITM + Thm.~\ref{thm:n44} & 44/48 & $2^{32.99\,\mathrm{a}}$ & $5.0\text{ GB}$ & 5/5 & 264.00 s & 156.71--501.06 s \\
2-blk pad, 119 B (Thm.~\ref{thm:pad45}) & Two-phase MITM & \textbf{45/48} & $2^{33.49\,\mathrm{a}}$ & $5.0\text{ GB}$ & \textbf{5/5} & \textbf{322.35 s} & 122.16--571.55 s \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Our contributions.}
Table~\ref{tab:main} summarizes our four results:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{SAT-free 39-step compression via a 1-bit borrow recurrence (Section~\ref{sec:n39}):} On the shifted Round-2 constant subspace, we prove that the coupled 2-word Round-2 core reduces to a deterministic 1-bit borrow chain evaluated branchlessly in five Kogge--Stone~\cite[Section~II]{kogge1973parallel} prefix stages (Theorem~\ref{thm:n39}). This runs in $O(1)$ memory and expected $2^{31.0}$ compression equivalents, solving $5/5$ benchmark targets and $20/20$ additional random replication targets ($100\%$) vs.\ 65--75\% for MiniSAT~\cite[Table~8]{semenov2020lmcs}.

  \item \textbf{Single-loop 40--44-step compression in $O(1)$ memory (Section~\ref{sec:n44}):} Pinning eleven Round-1 registers in $\{0, -1\}$ fixes eleven message words unconditionally---including all four words read in steps 40--43. Once outer $Q_{14}$ is chosen, all of Round~3 peels backward, replacing multi-hour Cube-and-Conquer SAT searches at 40--43 steps~\cite{zaikin2022ijcai,zaikin2024jair} with a seconds-scale straight-line loop over $Q_{15}$ and extending unpadded compression inversion to 44 steps in expected $2^{30.71}$ 44-step equivalents ($1.42\text{ s}$ median, Theorem~\ref{thm:n44}).

  \item \textbf{45-step compression via step-28 meet-in-the-middle (Section~\ref{sec:n45}):} At 45 steps, step~44 introduces $M_3$ from Column~3. Under the same eleven Round-1 pins, the forward chain from $Q_{15}$ and the backward chain from $M_3$ meet cleanly at step~28 with zero cross terms, pushing unpadded compression inversion to 45 steps in $2^{32.31}$ amortized single-pass equivalents ($2^{32.49}$ streaming / $2^{32.97}$ batch to first hit; $104.48\text{ s}$ median at $S=8$ slices / $2^{34.39}$ work, Theorem~\ref{thm:n45}).

  \item \textbf{First practical full RFC~1320 padded MD4 preimages at 40 and 45 steps (Section~\ref{sec:padded}):} Adapting our Round-1 pins to enforce the $\hex{0x80}$ delimiter byte, $\hex{0x00}$ padding, and 64-bit little-endian message bit length yields practical full-hash preimages for single-block 55-byte messages at 40 steps (expected $2^{37.08}$ equivalents, Theorem~\ref{thm:pad40}) and two-block 119-byte messages at 45 steps ($2^{33.49}$ amortized single-pass equivalents; $2^{36.60}$ at $S=16$ slices, Theorem~\ref{thm:pad45}).
\end{enumerate}
All five theorems, the RFC~1320 specification and Appendix~A.5 test vectors, and the $T^{(0)}$ preimage witnesses are additionally formalized and machine-checked in Lean~4 (Section~\ref{sec:eval}).

\paragraph{Scope and limitations.}
Three strict boundaries apply to these attacks:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Compression vs.\ padded hash:} Theorems~\ref{thm:n39}--\ref{thm:n45} compute $(M_{13}, M_{14}, M_{15})$ from internal state and invert only the raw $N$-step compression function, whereas Theorems~\ref{thm:pad40} and~\ref{thm:pad45} invert the full RFC~1320 padded hash function on valid 55-byte and 119-byte byte strings.
  \item \emph{Structural stop at 45 steps (and 40 steps for 1-block padded):} At 46 steps ($i = 0,\dots,45$), step~45 reads $M_{11}$ alongside step~44's $M_3$, coupling two unpinned Column-3 words into Round~3 and breaking the 2-arm split. In 1-block padded MD4, fixing $M_{15} = 0$ removes a Column-3 degree of freedom and forces shifting the unpinned column to Column~1 $\{M_1, M_5, M_9, M_{13}\}$, which Round~3 first reads at step~40 ($M_1$). Full 48-step MD4 ($2^{94.98}$--$2^{99.7}$~\cite{guo2010asiacrypt,zhong2010md4}) is unaffected.
  \item \emph{Uniform closing-residual heuristic:} Each theorem proves unconditionally over 32-bit modular arithmetic that any root of its 32-bit closing equation yields an exact preimage. Following standard practice~\cite{dobbertin1998md4,aoki2008sac}, expected complexities model this 32-bit residual as uniform in $\mathbb{Z}/2^{32}\mathbb{Z}$; proving unconditionally that a root exists for every $(IV, T)$ remains open.
\end{enumerate}

\section{Preliminaries and Truncation Conventions}
\label{sec:prelim}

All words are 32-bit unsigned integers, and all additions and subtractions are modulo $2^{32}$. We write $-1$ for the all-ones word $\hex{0xffffffff}$ in $\mathbb{Z}/2^{32}\mathbb{Z}$, and $\wedge$, $\vee$, $\oplus$, $\neg x = -1 - x$ for bitwise AND, OR, XOR, and complement. Cyclic left and right 32-bit rotations by $s$ bits are denoted $\rotl_s(x)$ and $\rotr_s(x)$. For a word $x$, $x_j \in \{0,1\}$ denotes bit $j$ ($0 \le j < 32$), $x[b..a]$ ($0 \le a \le b < 32$) denotes bits $a$ through $b$ inclusive, and $\wt(x) := \sum_{j=0}^{31} x_j$ denotes its Hamming weight.

\subsection{RFC 1320 MD4 Specification and Chaining Registers}
Let $IV = (A_0, B_0, C_0, D_0)$ be an arbitrary 128-bit chaining value. The standard RFC~1320 initialization vector is
\[
IV_{\mathrm{std}} = (\hex{0x67452301},\; \hex{0xefcdab89},\; \hex{0x98badcfe},\; \hex{0x10325476}),
\]
which satisfies $A_0 + C_0 = -1$, $B_0 + D_0 = -1$ ($D_0 = \neg B_0$), $B_0 \vee C_0 = -1$, and $\IF(B_0, C_0, D_0) = C_0$.

Loading $(Q_{-4}, Q_{-3}, Q_{-2}, Q_{-1}) = (A_0, D_0, C_0, B_0)$ so step~0 reads $(Q_{-4},\allowbreak Q_{-1},\allowbreak Q_{-2},\allowbreak Q_{-3}) = (A_0,\allowbreak B_0,\allowbreak C_0,\allowbreak D_0)$,\footnote{Wang et al.~\cite{wang2005md4} and Leurent~\cite{leurent2008md4} index the initial state $(Q_{-3}, Q_{-2}, Q_{-1}, Q_0)$ and write $Q_{i+1}$ at step $i$; adding $+1$ to every $Q$-subscript translates between the two conventions.} step $i \in \{0,\dots,N-1\}$ ($N \le 48$) computes
\begin{equation}
\label{eq:md4-fwd}
Q_i = \rotl_{s_i}\!\bigl(Q_{i-4} + f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) + M_{g(i)} + K_i\bigr),
\end{equation}
or equivalently isolates message word $M_{g(i)}$ from five consecutive registers:
\begin{equation}
\label{eq:md4-inv}
M_{g(i)} = \phi_i(Q_{i-4}, Q_{i-3}, Q_{i-2}, Q_{i-1}, Q_i) := \rotr_{s_i}(Q_i) - Q_{i-4} - f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) - K_i.
\end{equation}
The round functions, constants, message schedule $g(i)$, and rotation shifts $s_i$ are:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Round 1 ($0 \le i < 16$):} $f_i(x,y,z) = \IF(x,y,z) = (x \wedge y) \vee (\neg x \wedge z)$, $K_i = 0$, $g(i) = i$, and $s_{0..15} = (3, 7, 11, 19)^4$;
  \item \textbf{Round 2 ($16 \le i < 32$):} $f_i(x,y,z) = \MAJ(x,y,z) = (x \wedge y) \vee (x \wedge z) \vee (y \wedge z)$, $K_i = K_2 = \hex{0x5a827999}$, $g(i) = 4(i \bmod 4) + \lfloor (i-16)/4 \rfloor$, and $s_{16..31} = (3, 5, 9, 13)^4$;
  \item \textbf{Round 3 ($32 \le i < 48$):} $f_i(x,y,z) = \XOR(x,y,z) = x \oplus y \oplus z$, $K_i = K_3 = \hex{0x6ed9eba1}$, $g_{32..47} = (0, 8, 4, 12, 2, 10, 6, 14, 1, 9, 5, 13, 3, 11, 7, 15)$, and $s_{32..47} = (3, 9, 11, 15)^4$.
\end{itemize}
Unlike MD5~\cite{rfc1321}, equation~\eqref{eq:md4-fwd} adds no outer $+Q_{i-1}$ term after the rotation. Every Round-3 step $i \ge 32$ therefore peels backward for $Q_{i-4}$ whenever $(Q_i, Q_{i-1}, Q_{i-2}, Q_{i-3}, M_{g(i)})$ are known:
\begin{equation}
\label{eq:r3-peel}
Q_{i-4} = \rotr_{s_i}(Q_i) - (Q_{i-1} \oplus Q_{i-2} \oplus Q_{i-3}) - M_{g(i)} - K_3.
\end{equation}

\subsection{Truncation Conventions and RFC 1320 Padding}
A 128-bit target digest $T$ is unpacked into four little-endian words $(T_0, T_1, T_2, T_3)$. Two output conventions appear in the step-reduced MD4 literature ($N \ge 4$):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Compression without feed-forward (``no-FF'', matching SAT benchmarks~\cite{de2007sat,gribanova2018mipro,semenov2020lmcs,zaikin2022ijcai,zaikin2024jair}):} Step $i$ overwrites physical RFC~1320 register $A$ ($i \equiv 0 \pmod 4$), $D$ ($1$), $C$ ($2$), or $B$ ($3$) in place and outputs $(A, B, C, D) = (T_0, T_1, T_2, T_3)$ after step $N-1$ with no $IV$ addition, fixing $Q_i = T_{(-i) \bmod 4}$ for each $i \in \{N-4, N-3, N-2, N-1\}$.
  \item \textbf{Davies--Meyer compression (``DM'', with feed-forward, used for padded MD4):} Every step rotates $(a,d,c,b) \leftarrow (d,c,b,Q_i)$ and adds $IV$ wordwise after step $N-1$, fixing $(Q_{N-4},\allowbreak Q_{N-3},\allowbreak Q_{N-2},\allowbreak Q_{N-1}) = (T_0 - A_0,\allowbreak T_3 - D_0,\allowbreak T_2 - C_0,\allowbreak T_1 - B_0)$ for all $N$.
\end{enumerate}
For $N \equiv 0 \pmod 4$ (including $N = 40, 44, 48$), the register orderings coincide; for $N \not\equiv 0 \pmod 4$, both conventions fix the four terminal registers $(Q_{N-4},\allowbreak Q_{N-3},\allowbreak Q_{N-2},\allowbreak Q_{N-1})$ as known constants from $(IV, T)$. Our compression attacks apply identically to both.

For the full RFC~1320~\cite[Section~3]{rfc1320} padded hash of an $L$-byte message ($L \in \{55, 119\}$), appending byte $\hex{0x80}$, $\hex{0x00}$ padding bytes (none when $L \equiv 55 \pmod{64}$), and the 64-bit little-endian bit length $8L$ constrains the final block to $M_{13}[31..24] = \hex{0x80}$, $M_{14} = 8L$ ($440$ for $L=55$; $952$ for $L=119$), and $M_{15} = 0$, chained from $IV_{\mathrm{std}}$ under Davies--Meyer feed-forward.

\section{SAT-Free 39-Step Compression via Parallel-Prefix Borrow Filtering}
\label{sec:n39}

\paragraph{Idea of the attack.}
Shifting Dobbertin's 12-register Round-2 constant pattern~\cite{dobbertin1998md4,de2007sat} forward by four steps fixes nine of the sixteen message words as constants, allowing steps~38, 37, and~36 to peel backward from the target. For each candidate $Q_{31}$, steps~35--32 determine the four even message words $(M_{12}, M_4, M_8, M_0)$, Round~1 determines $Q_0,\dots,Q_{12}$, and step~18 fixes $Q_{14}$. Only steps~17 and~16 remain coupled in $(Q_{15}, Q_{13})$, linked by modular subtraction borrows. Rather than handing this 2-word core to a CDCL SAT solver~\cite{de2007sat,semenov2020lmcs}, we prove that at every bit position the outgoing subtraction borrow is uniquely determined by the known target words alone---even at bits where the majority gate output is undetermined---reducing 32-bit feasibility to a branchless 5-stage Kogge--Stone~\cite[Section~II]{kogge1973parallel} parallel-prefix test.

\paragraph{Subspace and coupled core.}
For a constant anchor $c \in \mathbb{Z}/2^{32}\mathbb{Z}$, pin twelve Round-2 registers:
\begin{equation}
\label{eq:m4-pins}
Q_{16} = Q_{17} = Q_{18} = Q_{20} = Q_{21} = Q_{22} = Q_{24} = Q_{25} = Q_{26} = Q_{28} = Q_{29} = Q_{30} = c.
\end{equation}
Because $\MAJ(c, c, u) = c$ for every $u$, steps $\{20,24,28\}$ ($s_i=3$), $\{21,25,29\}$ ($s_i=5$), and $\{22,26,30\}$ ($s_i=9$) collapse nine message words to three constants $\mu_r(c) := \rotr_r(c) - 2c - K_2$:
\begin{equation}
\label{eq:mu-consts}
M_1 = M_2 = M_3 = \mu_3(c), \qquad M_5 = M_6 = M_7 = \mu_5(c), \qquad M_9 = M_{10} = M_{11} = \mu_9(c).
\end{equation}
At $N = 39$ (steps $0,\dots,38$), $(Q_{35}, Q_{36}, Q_{37}, Q_{38})$ are fixed by $(IV, T)$ (specifically $(T_1, T_0, T_3, T_2)$ without feed-forward), and steps~38, 37, and~36 (reading $M_6, M_{10}, M_2$) peel backward via~\eqref{eq:r3-peel} to fix $(Q_{34}, Q_{33}, Q_{32})$ once per anchor $c$. Using $Q_{28} = Q_{29} = Q_{30} = c$ (so $Q_{30} \oplus Q_{29} \oplus Q_{31} = Q_{31}$ in step~32), each sweep value $Q_{31} \in \mathbb{Z}/2^{32}\mathbb{Z}$ determines the four even words from steps 35--32:
\begin{equation}
\label{eq:n39-even}
\begin{aligned}
M_{12} &= \rotr_{15}(Q_{35}) - (Q_{34} \oplus Q_{33} \oplus Q_{32}) - Q_{31} - K_3, \\
M_4 &= \rotr_{11}(Q_{34}) - c - (Q_{33} \oplus Q_{32} \oplus Q_{31}) - K_3, \\
M_8 &= \rotr_9(Q_{33}) - c - (Q_{32} \oplus Q_{31} \oplus c) - K_3, \qquad
M_0 = \rotr_3(Q_{32}) - c - Q_{31} - K_3.
\end{aligned}
\end{equation}
Round-1 steps $0,\dots,12$ determine $Q_0,\dots,Q_{12}$ forward via~\eqref{eq:md4-fwd}, and step~18 fixes $Y := Q_{14} = \rotr_9(c) - c - M_8 - K_2$. Steps 17 and 16 then reduce to the 2-word core in $(Q_{15}, Q_{13})$:
\begin{equation}
\label{eq:n39-core}
Q_{13} = U - \MAJ(c, Q_{15}, Y) \pmod{2^{32}}, \qquad \MAJ(Q_{15}, Y, Q_{13}) = V,
\end{equation}
with known words $U := \rotr_5(c) - M_4 - K_2$ and $V := \rotr_3(c) - Q_{12} - M_0 - K_2$.

At bit $j$ with incoming borrow $\beta_j \in \{0,1\}$ and $m_j := \MAJ(c_j, Q_{15,j}, Y_j)$, Table~\ref{tab:n39-cases} shows why the borrow chain decouples: whenever $U_j \oplus \beta_j = 0$, feasibility forces $m_j = V_j$, whereas whenever $U_j \oplus \beta_j = 1$, the outgoing borrow of $U_j - m_j - \beta_j$ equals $\neg U_j$ \emph{independently} of $m_j \in \{0,1\}$. Replacing the unknown $m_j$ by the known bit $V_j$ therefore produces the exact borrow at every bit.

\begin{table}[!t]
\centering
\caption{Bit-level feasibility and borrow propagation for system~\eqref{eq:n39-core} at bit $j$ with incoming borrow $\beta_j \in \{0,1\}$ and $m_j = \MAJ(c_j, Q_{15,j}, Y_j)$. In every feasible row, $\beta_{j+1}$ agrees identically with $G_j \vee (P_j \wedge \beta_j)$ where $G_j = \neg U_j \wedge V_j$ and $P_j = \neg U_j \vee V_j$.}
\label{tab:n39-cases}
\footnotesize
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}llllcc@{}}
\toprule
\textbf{Case at bit $j$} & \textbf{Feasibility} & \textbf{Valid $(Q_{13,j}, Q_{15,j})$} & \textbf{True borrow $\beta_{j+1}$} & \textbf{Feas.\ tuples} & \textbf{Sol.\ pairs} \\
\midrule
$c_j = Y_j$, $U_j \oplus \beta_j = 0$ & $V_j = Y_j$ & $(Y_j, 0)$, $(Y_j, 1)$ (free $u_j$) & $m_j = c_j = V_j$ & $2 / 4$ & $2 \times 2 = 4$ \\
$c_j = Y_j$, $U_j \oplus \beta_j = 1$ & all $V_j \in \{0,1\}$ & $(\neg Y_j, V_j)$ (unique) & $\neg U_j$ (indep.\ of $m_j$) & $4 / 4$ & $4 \times 1 = 4$ \\
$c_j \neq Y_j$, $U_j \oplus \beta_j = 0$ & all $V_j \in \{0,1\}$ & $(V_j, V_j)$ (unique) & $m_j = Q_{15,j} = V_j$ & $4 / 4$ & $4 \times 1 = 4$ \\
$c_j \neq Y_j$, $U_j \oplus \beta_j = 1$ & $V_j = Y_j$ & $(0,1)$, $(1,0)$ (branch $v_j$) & $\neg U_j$ (indep.\ of $m_j$) & $2 / 4$ & $2 \times 2 = 4$ \\
\midrule
\multicolumn{4}{@{}l}{\textbf{Total over all $16$ bit tuples $(c_j, Y_j, U_j, V_j) \in \{0,1\}^4$ (for fixed $\beta_j$):}} & \textbf{$12 / 16$ ($3/4$)} & \textbf{$16$ ($1.0$ avg)} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{theorem}[39-Step Borrow Filter and Parameterization]
\label{thm:n39}
For any $(U, V, Y, c) \in (\mathbb{Z}/2^{32}\mathbb{Z})^4$, define borrow-generate $G := \neg U \wedge V$, borrow-propagate $P := \neg U \vee V$, and the 32-bit borrow word $b$ with $b_0 = 0$ and $b_{j+1} = G_j \vee (P_j \wedge b_j)$ for $0 \le j < 31$ (computed in five Kogge--Stone prefix stages).
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Exact feasibility:} System~\eqref{eq:n39-core} admits a solution $(Q_{15}, Q_{13}) \in (\mathbb{Z}/2^{32}\mathbb{Z})^2$ if and only if
  \begin{equation}
  \label{eq:ks-test}
  (V \oplus Y) \wedge (U \oplus V \oplus c \oplus b) = 0.
  \end{equation}
  \item \textbf{Bijective parameterization and 39-step closure:} Whenever~\eqref{eq:ks-test} holds, set $E := \neg(c \oplus Y)$, $X := U \oplus c \oplus Y \oplus b$, $F_{\mathrm{free}} := E \wedge \neg X$, and $F_{\mathrm{br}} := \neg E \wedge \neg X$. Writing $u \subseteq F$ for $(u \wedge \neg F) = 0$, all solutions of~\eqref{eq:n39-core} are given bijectively over submasks $u \subseteq F_{\mathrm{free}}$ and $v \subseteq F_{\mathrm{br}}$ by
  \[
  Q_{13}(v) = \bigl(E \wedge (U \oplus c \oplus b)\bigr) \vee \bigl(\neg E \wedge X \wedge V\bigr) \vee v, \quad
  Q_{15}(u,v) = \bigl(V \wedge \neg(F_{\mathrm{free}} \vee F_{\mathrm{br}})\bigr) \vee (F_{\mathrm{br}} \oplus v) \vee u.
  \]
  When $(U, V, Y)$ arise from $(IV, T, c, Q_{31})$ via~\eqref{eq:m4-pins}--\eqref{eq:n39-core}, setting $M_{13} = \phi_{13}(Q_9,\allowbreak Q_{10},\allowbreak Q_{11},\allowbreak Q_{12},\allowbreak Q_{13})$, $M_{14} = \phi_{14}(Q_{10},\allowbreak Q_{11},\allowbreak Q_{12},\allowbreak Q_{13},\allowbreak Y)$, $M_{15} = \phi_{15}(Q_{11},\allowbreak Q_{12},\allowbreak Q_{13},\allowbreak Y,\allowbreak Q_{15})$, and $Q_{19+4k} = \rotl_{13}(Q_{15+4k} + c + M_{12+k} + K_2)$ ($k \in \{0,1,2\}$) yields an exact 39-step preimage of $T$ if and only if
  \begin{equation}
  \label{eq:n39-close}
  Q_{27} + M_{15} = \rotr_{13}(Q_{31}) - c - K_2 \pmod{2^{32}}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix bit $j$ with incoming borrow $\beta_j$. Subtracting $m_j = \MAJ(c_j, Q_{15,j}, Y_j)$ from $U_j$ gives $Q_{13,j} = U_j \oplus m_j \oplus \beta_j$ and outgoing borrow $\beta_{j+1} = (\neg U_j \wedge m_j) \vee ((\neg U_j \vee m_j) \wedge \beta_j)$. Checking the four partitions of $(c_j \stackrel{?}{=} Y_j,\; U_j \oplus \beta_j \in \{0,1\})$ produces the four rows of Table~\ref{tab:n39-cases}:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item In rows 1 and 3 ($U_j \oplus \beta_j = 0$), feasibility yields $m_j = V_j$, so $\beta_{j+1} = G_j \vee (P_j \wedge \beta_j)$ holds directly.
  \item In rows 2 and 4 ($U_j \oplus \beta_j = 1$), we have $(U_j, \beta_j) \in \{(1,0), (0,1)\}$. For both pairs, $(\neg U_j \wedge m) \vee ((\neg U_j \vee m) \wedge \beta_j) = \neg U_j$ for \emph{every} $m \in \{0,1\}$; substituting $V_j$ for $m_j$ gives the identical borrow $\neg U_j = G_j \vee (P_j \wedge \beta_j)$.
\end{itemize}
In all four rows, the bitwise failure condition ($V_j \neq Y_j$ in rows 1 or 4) equals $(V_j \oplus Y_j) \wedge (U_j \oplus V_j \oplus c_j \oplus \beta_j) = 1$. By induction on $j$, if all 32 bits are feasible then $b = \beta$ and~\eqref{eq:ks-test} equals $0$; otherwise, at the least infeasible bit $j^*$, $b_{j^*} = \beta_{j^*}$ and bit $j^*$ of~\eqref{eq:ks-test} equals $1$. The closed-form masks $(Q_{13}(v), Q_{15}(u,v))$ transcribe the four valid bit sets of Table~\ref{tab:n39-cases}, and every step $i \neq 31$ holds by construction of $Q_0\dots Q_{12}$, $(M_{13}, M_{14}, M_{15})$, $(Q_{19}, Q_{23}, Q_{27})$,~\eqref{eq:mu-consts}, and~\eqref{eq:n39-even}, leaving only step~31~\eqref{eq:n39-close}. Conversely, because each MD4 step~\eqref{eq:md4-fwd} is bijective on the 4-register window for a fixed block $M$, forward evaluation across the suffix steps $32,\dots,38$ is injective (formalized as \texttt{runFwd\_inj} in Lean~4), so $\mathrm{MD4}_{39}(IV, M) = T$ forces $(Q_{28}, Q_{29}, Q_{30}, Q_{31})$ and hence~\eqref{eq:n39-close}.
\end{proof}

\begin{remark}[Survival Density and Complexity]
\label{rem:n39-cost}
Summing the last two columns of Table~\ref{tab:n39-cases} shows that for each incoming borrow $b_j$, $12/16 = 3/4$ of bit tuples $(c_j, Y_j, U_j, V_j)$ pass~\eqref{eq:ks-test}, and each passing bit averages $16/12 = 4/3$ valid $(Q_{13,j}, Q_{15,j})$ pairs. Under uniform $(U,V,Y)$, filter~\eqref{eq:ks-test} rejects $1 - (3/4)^{32} \approx 99.990\%$ of $Q_{31}$ candidates (survival rate $(3/4)^{32} \approx 2^{-13.28}$) while each survivor expands to $(4/3)^{32} \approx 2^{13.28}$ submask pairs $(u,v)$, giving $(3/4)^{32}(4/3)^{32} = 1$ expected closure per $Q_{31}$. Each $Q_{31}$ performs 4 subtractions~\eqref{eq:n39-even}, 13 Round-1 steps, the 5-stage Kogge--Stone filter (17 bitwise operations and 10 shifts, $\approx 2$ steps), and $1$ amortized 4-step closure ($\approx 19.5$ step-equivalents $= 0.50$ of a 39-step compression), totaling $\approx 0.50 \cdot 2^{32} = 2^{31.0}$ 39-step equivalents in $O(1)$ memory.
\end{remark}

\section{Single-Loop 40--44-Step Compression in \texorpdfstring{$O(1)$}{O(1)} Memory}
\label{sec:n44}

\paragraph{Geometric idea: aligning Round-1 pins with Round-3 columns.}
Round~3 of MD4 processes the four stride-4 message columns in the order $\mathrm{Col.\ }0, \mathrm{Col.\ }2, \mathrm{Col.\ }1, \mathrm{Col.\ }3$:
\[
\underbrace{M_0, M_8, M_4, M_{12}}_{\text{Col.\ 0 (steps 32--35)}},\qquad
\underbrace{M_2, M_{10}, M_6, M_{14}}_{\text{Col.\ 2 (steps 36--39)}},\qquad
\underbrace{M_1, M_9, M_5, M_{13}}_{\text{Col.\ 1 (steps 40--43)}},\qquad
\underbrace{M_3, M_{11}, M_7, M_{15}}_{\text{Col.\ 3 (steps 44--47)}}.
\]
As illustrated in Figure~\ref{fig:schedule}, Column~3 $\{M_3, M_7, M_{11}, M_{15}\}$ occupies the final four steps of MD4 (steps 44--47) and is never read anywhere in steps 32--43. If we pin eleven Round-1 registers in $\{0, -1\}$ so that only Column-3 registers $\{Q_3, Q_7, Q_{11}, Q_{15}\}$ and outer anchor $Q_{14}$ remain free, the $\IF$ gates in steps 4--14 cancel $Q_3, Q_7, Q_{11}$ completely (Table~\ref{tab:r1-schedule}). All twelve message words outside Column~3 are therefore fixed once $Q_{14}$ is chosen, allowing steps $N-1 \to 32$ to peel backward deterministically for any $N \le 44$.

\begin{figure}[!t]
\centering
{\scriptsize
\setlength{\unitlength}{1mm}%
\setlength{\fboxsep}{0pt}%
\setlength{\fboxrule}{0.5pt}%
\newcommand{\mcell}[3]{%
  \fcolorbox{#1}{#2}{\parbox[c][4.8mm][c]{9.2mm}{\centering #3}}%
}%
\newcommand{\tbar}[4]{%
  \fcolorbox{#1}{#2}{\parbox[c][5.2mm][c]{#3}{\centering #4}}%
}%
\begin{picture}(154,40)(0,-6)
  \put(0,31.2){\makebox(40.5,3.5)[c]{\textbf{$4\times 4$ Message Columns}}}
  \put(0,27.0){\makebox(9.5,3)[c]{\textcolor{blue!65!black}{\textbf{Col.\ 0}}}}
  \put(10.3,27.0){\makebox(9.5,3)[c]{\textcolor{blue!65!black}{\textbf{Col.\ 1}}}}
  \put(20.6,27.0){\makebox(9.5,3)[c]{\textcolor{blue!65!black}{\textbf{Col.\ 2}}}}
  \put(30.9,27.0){\makebox(9.5,3)[c]{\textcolor{orange!80!black}{\textbf{Col.\ 3}}}}

  \put(0,21.4){\mcell{blue!45!black}{blue!8}{$M_0$}}
  \put(10.3,21.4){\mcell{blue!45!black}{blue!8}{$M_1$}}
  \put(20.6,21.4){\mcell{blue!45!black}{blue!8}{$M_2$}}
  \put(30.9,21.4){\mcell{orange!80!black}{orange!18}{\textbf{$M_3$}}}

  \put(0,15.5){\mcell{blue!45!black}{blue!8}{$M_4$}}
  \put(10.3,15.5){\mcell{blue!45!black}{blue!8}{$M_5$}}
  \put(20.6,15.5){\mcell{blue!45!black}{blue!8}{$M_6$}}
  \put(30.9,15.5){\mcell{orange!80!black}{orange!18}{\textbf{$M_7$}}}

  \put(0,9.6){\mcell{blue!45!black}{blue!8}{$M_8$}}
  \put(10.3,9.6){\mcell{blue!45!black}{blue!8}{$M_9$}}
  \put(20.6,9.6){\mcell{blue!45!black}{blue!8}{$M_{10}$}}
  \put(30.9,9.6){\mcell{orange!80!black}{orange!18}{\textbf{$M_{11}$}}}

  \put(0,3.7){\mcell{blue!45!black}{blue!8}{$M_{12}$}}
  \put(10.3,3.7){\mcell{blue!45!black}{blue!8}{$M_{13}$}}
  \put(20.6,3.7){\mcell{blue!45!black}{blue!8}{$M_{14}$}}
  \put(30.9,3.7){\mcell{orange!80!black}{orange!18}{\textbf{$M_{15}$}}}

  \put(0,-1.8){\makebox(29.8,3.2)[c]{\textcolor{blue!65!black}{12 fixed (R1 pins + $Q_{14}$)}}}
  \put(30.9,-1.8){\makebox(9.5,3.2)[c]{\textcolor{orange!80!black}{\textbf{free}}}}

  \put(57,31.2){\makebox(97,3.5)[c]{\textbf{48-Step Schedule Alignment (Theorems~\ref{thm:n44} and~\ref{thm:n45})}}}

  \put(42.5,22.8){\makebox(13.5,5.2)[r]{\textbf{Round 1}}}
  \put(57.5,22.8){\tbar{blue!45!black}{blue!8}{58.5mm}{11 pins in $\{0,-1\}$ + $Q_{14}$ $\Rightarrow$ fixes Cols.\ 0--2}}
  \put(117.5,22.8){\tbar{orange!80!black}{orange!18}{36.0mm}{$Q_{3,7,11}$; close step 15}}

  \put(42.5,13.6){\makebox(13.5,5.2)[r]{\textbf{Round 2}}}
  \put(57.5,13.6){\tbar{blue!45!black}{blue!8}{58.5mm}{16--27: Cols.\ 0--2 (fwd.\ from $Q_{15}$)}}
  \put(117.5,13.6){\tbar{orange!80!black}{orange!18}{36.0mm}{28--31: $M_3, M_7, M_{11}, M_{15}$}}
  \put(78.5,8.0){\makebox(43.5,3.2)[r]{\textcolor{red!75!black}{\textbf{Step 28 ($M_3$): 45-step MITM join $\uparrow$}}}}

  \put(42.5,2.2){\makebox(13.5,5.2)[r]{\textbf{Round 3}}}
  \put(57.5,2.2){\tbar{blue!45!black}{blue!8}{18.8mm}{32--35: Col.\ 0}}
  \put(77.3,2.2){\tbar{blue!45!black}{blue!8}{18.8mm}{36--39: Col.\ 2}}
  \put(97.1,2.2){\tbar{blue!45!black}{blue!8}{18.9mm}{40--43: Col.\ 1}}
  \put(117.5,2.2){\tbar{orange!80!black}{orange!18}{36.0mm}{44--47: $M_3, M_{11}, M_7, M_{15}$}}

  \put(57.5,-2.3){\makebox(58.5,2.5)[c]{\textcolor{blue!65!black}{$\leftarrow\mkern-6mu\rule[0.52ex]{54.5mm}{0.5pt}$}}}
  \put(57.5,-5.3){\makebox(58.5,3.0)[c]{\textcolor{blue!65!black}{\textbf{Backward peel for $N \le 44$ (and from $M_3$ for $N=45$)}}}}
\end{picture}%
}
\caption{Column alignment underlying Theorems~\ref{thm:n44} and~\ref{thm:n45}. Pinning Columns~0, 1, and~2 in Round~1 confines all four unpinned words $\{M_3, M_7, M_{11}, M_{15}\}$ to steps 28--31 of Round~2 and steps 44--47 of Round~3.}
\label{fig:schedule}
\end{figure}

\paragraph{The 11-pin Round-1 subspace.}
Fix the eleven chaining-value-independent Round-1 pins
\begin{equation}
\label{eq:g44-pins}
Q_0 = Q_5 = Q_6 = Q_9 = Q_{10} = Q_{13} = -1, \qquad Q_1 = Q_2 = Q_4 = Q_8 = Q_{12} = 0,
\end{equation}
and the eleven constant message words (for any $IV = (A_0, B_0, C_0, D_0)$):
\begin{equation}
\label{eq:g44-words}
\begin{aligned}
M_0 &= -1 - A_0 - \IF(B_0, C_0, D_0), & M_1 &= -D_0 - B_0, & M_2 &= -C_0 - B_0, \\
M_4 &= M_8 = M_9 = M_{12} = M_{13} = 1, & M_5 &= M_6 = -1, & M_{10} &= 0.
\end{aligned}
\end{equation}
Under $IV_{\mathrm{std}}$, equation~\eqref{eq:g44-words} evaluates to $M_0 = 0$, $M_1 = 1$, and $M_2 = \hex{0x77777779}$.

\begin{table}[!t]
\centering
\caption{Round-1 step schedule under the 11-pin assignment~\eqref{eq:g44-pins}. In every non-Column-3 step $i \notin \{3,7,11,15\}$, the $\IF$ gate absorbs the unpinned neighbor $Q_3, Q_7,$ or $Q_{11}$, fixing $M_i$ unconditionally.}
\label{tab:r1-schedule}
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{}@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Step(s)} & \textbf{Registers $(Q_{i-4}, Q_{i-3}, Q_{i-2}, Q_{i-1}, Q_i)$} & \textbf{Collapsed $\IF$} & \textbf{Resulting equation} \\
\midrule
$i = 0$ & $(A_0, D_0, C_0, B_0, -1)$ & $\IF(B_0, C_0, D_0)$ & $M_0 = -1 - A_0 - \IF(B_0, C_0, D_0)$ \\
$i = 1$ & $(D_0, C_0, B_0, -1, 0)$   & $\IF(-1, B_0, C_0) = B_0$ & $M_1 = -D_0 - B_0$ \\
$i = 2$ & $(C_0, B_0, -1, 0, 0)$     & $\IF(0, -1, B_0) = B_0$ & $M_2 = -C_0 - B_0$ \\
\midrule
$i = 4$ & $(-1, 0, 0, Q_3, 0)$       & $\IF(Q_3, 0, 0) = 0$ & $M_4 = 0 - (-1) - 0 = 1$ \\
$i \in \{8, 12\}$ & $(0, -1, -1, Q_{i-1}, 0)$ & $\IF(Q_{i-1}, -1, -1) = -1$ & $M_8 = M_{12} = 0 - 0 - (-1) = 1$ \\
$i = 5$ & $(0, 0, Q_3, 0, -1)$       & $\IF(0, Q_3, 0) = 0$ & $M_5 = -1 - 0 - 0 = -1$ \\
$i \in \{9, 13\}$ & $(-1, -1, Q_{i-2}, 0, -1)$ & $\IF(0, Q_{i-2}, -1) = -1$ & $M_9 = M_{13} = -1 - (-1) - (-1) = 1$ \\
$i = 6$ & $(0, Q_3, 0, -1, -1)$      & $\IF(-1, 0, Q_3) = 0$ & $M_6 = -1 - 0 - 0 = -1$ \\
$i = 10$ & $(-1, Q_7, 0, -1, -1)$    & $\IF(-1, 0, Q_7) = 0$ & $M_{10} = -1 - (-1) - 0 = 0$ \\
$i = 14$ & $(-1, Q_{11}, 0, -1, Q_{14})$ & $\IF(-1, 0, Q_{11}) = 0$ & $M_{14} = \rotr_{11}(Q_{14}) + 1$ \\
\midrule
$i = 3$ & $(B_0, -1, 0, 0, Q_3)$     & $\IF(0, 0, -1) = -1$ & $Q_3 = \rotl_{19}(B_0 - 1 + M_3)$ \\
$i \in \{7, 11\}$ & $(Q_{i-4}, 0, -1, -1, Q_i)$ & $\IF(-1, -1, 0) = -1$ & $Q_i = \rotl_{19}(Q_{i-4} - 1 + M_i)$ \\
$i = 15$ & $(Q_{11}, 0, -1, Q_{14}, Q_{15})$ & $\IF(Q_{14}, -1, 0) = Q_{14}$ & $M_{15}^{\mathrm{R1}} = \rotr_{19}(Q_{15}) - Q_{11} - Q_{14}$ \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Straight-line reconstruction $\mathrm{BuildM}_N$.}
For any $N \in \{40,\dots,44\}$, chaining value $IV$, target $T$ fixing $(Q_{N-4}, Q_{N-3}, Q_{N-2}, Q_{N-1})$, outer anchor $Q_{14}$, and loop candidate $Q_{15} \in \mathbb{Z}/2^{32}\mathbb{Z}$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \emph{Outer Round-3 peel (once per $Q_{14}$):} Set $M_{14} = \rotr_{11}(Q_{14}) + 1$ and peel steps $i = N-1,\dots,32$ backward via~\eqref{eq:r3-peel} using~\eqref{eq:g44-words} and $M_{14}$ to obtain $(Q_{28}, Q_{29}, Q_{30}, Q_{31})$.
  \item \emph{Inner $Q_{15}$ loop (branch-free 32-bit arithmetic):} Starting from $(Q_{12},\allowbreak Q_{13},\allowbreak Q_{14},\allowbreak Q_{15}) = (0,\allowbreak -1,\allowbreak Q_{14},\allowbreak Q_{15})$, evaluate Round-2 steps $i = 16,\dots,27$ forward via~\eqref{eq:md4-fwd}, extract Column~3 from steps $28,\dots,31$:
  \[
  M_{4k+3} = \rotr_{s_{28+k}}(Q_{28+k}) - Q_{24+k} - \MAJ(Q_{27+k}, Q_{26+k}, Q_{25+k}) - K_2 \quad (k \in \{0,1,2\}),
  \]
  and $M_{15}^{\mathrm{R2}} = \rotr_{13}(Q_{31}) - Q_{27} - \MAJ(Q_{30}, Q_{29}, Q_{28}) - K_2$, then compute $Q_3, Q_7, Q_{11}$ and $M_{15}^{\mathrm{R1}}$ via the bottom three rows of Table~\ref{tab:r1-schedule}. Setting $M_{15} := M_{15}^{\mathrm{R2}}$ yields $\mathrm{BuildM}_N(IV,\allowbreak T,\allowbreak Q_{14},\allowbreak Q_{15})$.
\end{enumerate}

\begin{theorem}[40--44-Step Subspace Consistency]
\label{thm:n44}
For every $N \in \{40,\dots,44\}$, every chaining value $IV$, every 128-bit target $T$, and every pair $(Q_{14}, Q_{15}) \in (\mathbb{Z}/2^{32}\mathbb{Z})^2$, the block $M = \mathrm{BuildM}_N(IV,\allowbreak T,\allowbreak Q_{14},\allowbreak Q_{15})$ satisfies~\eqref{eq:md4-fwd} across all steps $i \in \{0,\dots,N-1\} \setminus \{15\}$ with the pins~\eqref{eq:g44-pins}, while step~15 holds if and only if $M_{15}^{\mathrm{R2}} = M_{15}^{\mathrm{R1}}$. Consequently, $M_{15}^{\mathrm{R2}} = M_{15}^{\mathrm{R1}} \iff \mathrm{MD4}_N(IV, M) = T$ on this pinned subspace.
\end{theorem}

\begin{proof}
Every Round-1 step $i \in \{0,\dots,15\}$ is verified directly by the corresponding row of Table~\ref{tab:r1-schedule}: the first ten rows establish that $M_i$ ($i \notin \{3,7,11,15\}$) matches~\eqref{eq:g44-words} and $M_{14} = \rotr_{11}(Q_{14}) + 1$ independently of $(Q_3, Q_7, Q_{11})$, while the last three rows verify $(Q_3, Q_7, Q_{11})$ and show that step~15 holds iff $M_{15} := M_{15}^{\mathrm{R2}}$ equals $M_{15}^{\mathrm{R1}}$. In Round~2, steps $16,\dots,27$ hold by forward evaluation and steps $28,\dots,31$ hold by definition of $(M_3, M_7, M_{11}, M_{15}^{\mathrm{R2}})$. In Round~3, steps $32,\dots,N-1$ hold bijectively by the backward peel~\eqref{eq:r3-peel} from the terminal registers of $T$. Because each MD4 step~\eqref{eq:md4-fwd} is bijective on the 4-register window for a fixed block $M$, forward evaluation across steps $16,\dots,N-1$ is injective (\texttt{runFwd\_inj} in Lean~4), so $\mathrm{MD4}_N(IV, M) = T$ conversely forces the post-step-15 window $(0, -1, Q_{14}, Q_{15})$ and hence $M_{15}^{\mathrm{R2}} = M_{15}^{\mathrm{R1}}$.
\end{proof}

\begin{remark}[Step-Equivalent Cost]
\label{rem:n44-cost}
Inside the $Q_{15}$ loop, step~16 uses $\MAJ(Q_{15},\allowbreak Q_{14},\allowbreak -1) = Q_{15} \vee Q_{14}$ and the target part of step~31 is loop-invariant. Each candidate executes 11 full Round-2 steps (17--27), 3 $\MAJ$ extractions (28--30), and 6 mux-free updates ($16, 31, 3, 7, 11, 15$)---under $18$ step-equivalents independently of $N \in \{40,\dots,44\}$. Dividing $18.0 \cdot 2^{32}$ by $N$ yields $2^{30.81}$, $2^{30.78}$, $2^{30.74}$, and $2^{30.71}$ $N$-step equivalents at $N = 41, 42, 43, 44$ (Table~\ref{tab:main}), all in $O(1)$ memory ($<1\text{ KB}$ RAM).
\end{remark}

\section{45-Step Compression via Step-28 Meet-in-the-Middle}
\label{sec:n45}

\paragraph{Idea of the attack.}
Extending from 44 to 45 steps adds step~44, which reads $M_3$---the first word of our unpinned Column~3 (Figure~\ref{fig:schedule}). Under the same eleven Round-1 pins~\eqref{eq:g44-pins} and a fixed outer $Q_{14}$, the twelve fixed words outside Column~3 occupy \emph{both} the first three quarters of Round~2 (steps 16--27) and the entire prefix of Round~3 (steps 32--43). This creates an exact, zero-cross-term meet-in-the-middle split right at step~28 (the Round-2 step that reads $M_3$):
\begin{center}
\footnotesize
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Partition} & \textbf{Steps covered} & \textbf{Dependency (for fixed $Q_{14}$)} \\
\midrule
Forward arm  & Round-2 steps $16 \to 27$ (reads 12 fixed words) & Depends \emph{only} on $Q_{15} \in \mathbb{Z}/2^{32}\mathbb{Z}$ \\
Backward arm & Round-3 step $44$ ($M_3$), then $43 \to 32$ (12 fixed words) & Depends \emph{only} on $M_3 \in \mathbb{Z}/2^{32}\mathbb{Z}$ \\
\textbf{Join} & \textbf{Round-2 step $28$ ($M_3$): $\Phi_{\mathrm{fwd}}(Q_{15}) = \Phi_{\mathrm{bwd}}(M_3)$} & \textbf{32-bit match $\to$ close on step 15} \\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[45-Step Step-28 Decoupling]
\label{thm:n45}
Let $N = 45$, fix the eleven Round-1 pins~\eqref{eq:g44-pins}, the eleven constants~\eqref{eq:g44-words}, an outer word $Q_{14} \in \mathbb{Z}/2^{32}\mathbb{Z}$ with $M_{14} = \rotr_{11}(Q_{14}) + 1$, and terminal registers $(Q_{41}, Q_{42}, Q_{43}, Q_{44})$ determined by $(IV, T)$ (namely $(T_3, T_2, T_1, T_0)$ without feed-forward).
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Forward arm (independent of $M_3$ and $T$):} For $Q_{15} \in \mathbb{Z}/2^{32}\mathbb{Z}$, evaluate Round-2 steps $16,\dots,27$ forward from $(0, -1, Q_{14}, Q_{15})$ to obtain $(Q_{24}, Q_{25}, Q_{26}, Q_{27})$ and define
  \[
  \Phi_{\mathrm{fwd}}(Q_{15}) := Q_{24}(Q_{15}) + \MAJ\bigl(Q_{27}(Q_{15}), Q_{26}(Q_{15}), Q_{25}(Q_{15})\bigr) + K_2 \pmod{2^{32}}.
  \]
  \item \textbf{Backward arm (independent of $Q_{15}$):} For $M_3 \in \mathbb{Z}/2^{32}\mathbb{Z}$, set $Q_{40}(M_3) := \rotr_3(Q_{44}) - (Q_{43} \oplus Q_{42} \oplus Q_{41}) - M_3 - K_3$, peel Round-3 steps $43,\dots,32$ backward via~\eqref{eq:r3-peel} to obtain $(Q_{28}, Q_{29}, Q_{30}, Q_{31})$, and define
  \[
  \Phi_{\mathrm{bwd}}(M_3) := \rotr_3\bigl(Q_{28}(M_3)\bigr) - M_3 \pmod{2^{32}}.
  \]
\end{enumerate}
Step~28 holds if and only if $\Phi_{\mathrm{fwd}}(Q_{15}) = \Phi_{\mathrm{bwd}}(M_3)$. For every matching pair $(Q_{15}, M_3)$, extracting $(M_7, M_{11}, M_{15}^{\mathrm{R2}})$ from steps $29, 30, 31$ and $(Q_3, Q_7, Q_{11})$ from steps $3, 7, 11$ as in $\mathrm{BuildM}_{44}$ satisfies all steps $i \in \{0,\dots,44\} \setminus \{15\}$ identically, and yields an exact 45-step preimage of $T$ if and only if $M_{15}^{\mathrm{R2}} = \rotr_{19}(Q_{15}) - Q_{11} - Q_{14}$.
\end{theorem}

\begin{proof}
Steps $16,\dots,27$ read $\{M_0, M_4, M_8, M_{12}, M_1, M_5, M_9, M_{13}, M_2, M_6, M_{10}, M_{14}\}$, none of which lie in $\{M_3, M_7, M_{11}, M_{15}\}$, so $(Q_{24},\dots,Q_{27})$ depends solely on $Q_{15}$. Conversely, step~44 fixes $Q_{40}(M_3)$ and steps $43,\dots,32$ read the same twelve fixed words, so $(Q_{28},\dots,Q_{31})$ depends solely on $M_3$. At step~28 ($g(28)=3$, $s_{28}=3$), equation~\eqref{eq:md4-inv} states $M_3 = \rotr_3(Q_{28}) - Q_{24} - \MAJ(Q_{27}, Q_{26}, Q_{25}) - K_2$, which rearranges to $\Phi_{\mathrm{bwd}}(M_3) = \Phi_{\mathrm{fwd}}(Q_{15})$. All remaining steps---including injectivity of the fixed-block forward transition across steps $16,\dots,44$ (\texttt{runFwd\_inj}) for the converse direction of the step-15 equivalence---follow identically to Theorem~\ref{thm:n44}.
\end{proof}

\begin{remark}[Time--Memory Trade-Off, Restart Factor, and Prefix Slicing]
\label{rem:n45-cost}
For a fixed $Q_{14}$, joining $2^{32}$ forward keys against $2^{32}$ backward keys yields $\approx 2^{32}$ exact step-28 matches and $\mathrm{Poisson}(1)$ expected preimages on the 32-bit step-15 check. Evaluating the forward arm takes $12.75 \cdot 2^{32}$ step-equivalents, evaluating the backward arm takes $13.0 \cdot 2^{32}$ step-equivalents, and recomputing intermediate registers only on the $\approx 2^{32}$ total matches takes $30.0 \cdot 2^{32}$ step-equivalents. A single-pass join ($S = 1$, bare table payload $8 \cdot 2^{32} = 34.36\text{ GB} = 32.0\text{ GiB}$ of 8-byte \texttt{(key, index)} pairs) therefore has \emph{amortized} cost $(55.75/45) \cdot 2^{32} \approx 1.24 \cdot 2^{32} \approx 2^{32.31}$ 45-step equivalents per expected solution. Accounting for geometric outer-round restarts---since a fixed $Q_{14}$ succeeds with probability $1 - e^{-1} \approx 63.2\%$, requiring $1/(1 - e^{-1}) \approx 1.582$ expected outer $Q_{14}$ rounds until the first hit (cf.\ Table~\ref{tab:witnesses}, where $T^{(0)}$ and $T^{(3)}$ advance past the initial seed $\hex{0x13579bdf}$)---streaming the backward arm and halting upon first hit requires $1.582$ forward-table builds and $1.0$ expected total backward/verification pass, costing $(1.582 \times 12.75 + 43.0)/45 \cdot 2^{32} \approx 2^{32.49}$ equivalents (or $1.582 \times 55.75/45 \cdot 2^{32} \approx 2^{32.97}$ if both slabs are materialized and sorted in full per $Q_{14}$). To bound RAM on a laptop without disk I/O, we partition the 32-bit key prefix into $S = 2^b$ slices ($\Phi[31..32-b] = s$), storing $2^{32-b}$ pairs per slice and re-streaming both arms across slices at amortized work $\bigl((25.75\,S + 30.0)/45\bigr)\cdot 2^{32}$ equivalents---giving $2^{34.39}$ equivalents at $S = 8$ ($b = 3$), where the $2 \times 8 \cdot 2^{29} = 8.59\text{ GB}$ ($8.0\text{ GiB}$) two-slab payload corresponds to $9.9\text{ GB}$ measured peak RSS including radix-sort buffers and allocator overhead. Memory-bandwidth and sorting overhead account for the larger wall-clock ratio between $104.48\text{ s}$ here and $1.42\text{ s}$ for the register-only loop of Theorem~\ref{thm:n44}.
\end{remark}

\section{Full RFC 1320 Padded MD4 Preimages at 40 and 45 Steps}
\label{sec:padded}

We now modify our Round-1 subspaces so that the final 64-byte block satisfies strict RFC~1320 Merkle--Damg\aa rd padding ($M_{13}[31..24] = \hex{0x80}$, $M_{14} = 8L$, $M_{15} = 0$) from $IV_{\mathrm{std}}$ with Davies--Meyer feed-forward.

\subsection{Single-Block 55-Byte Padded MD4 at 40 Steps}
\label{sec:pad40}

\paragraph{Idea of the construction.}
For a single-block 55-byte message ($8L = 440$), fixing $M_{15} = 0$ removes a Column-3 degree of freedom, so we shift the unpinned Round-1 column to the odd Column~1 $\{M_1, M_5, M_9, M_{13}\}$ while pinning $M_{14} = 440$ and $M_{15} = 0$. Because neither Round-3 steps 32--39 (Columns~0 and~2) nor Round-2 steps 24--31 (Columns~2 and~3) read Column~1, sixteen consecutive steps ($39 \to 24$) peel backward from the target before the search loop begins. Inside the loop, each candidate $Q_{13}$ evaluates just five steps (15--19) to test the 1-byte delimiter $M_{13}[31..24] = \hex{0x80}$, running the remaining closure on only $1/256$ of trials. Because jointly hitting the 8-bit delimiter and the 32-bit step-1 closing equation requires $\approx 2^{40}$ trials (exceeding a single $2^{32}$ sweep of $Q_{13}$), we relax $Q_{12} = -1$ to near-all-ones masks $Q_{12} = c_{12}$ and restrict $Q_{13}$ to zero wherever $c_{12}$ has cleared bits so step~14 still collapses to $M_{14} = 440$.

Choose a near-all-ones mask $c_{12} \in \mathbb{Z}/2^{32}\mathbb{Z}$ and fix the eleven Round-1 pins
\begin{equation}
\label{eq:pad40-pins}
\begin{aligned}
Q_0 &= B_0, \qquad Q_2 = Q_6 = Q_{10} = 0, \qquad Q_3 = Q_4 = Q_7 = Q_8 = Q_{11} = -1, \\
Q_{12} &= c_{12}, \qquad Q_{14} = \rotl_{11}(439) = \hex{0x000db800},
\end{aligned}
\end{equation}
which determine twelve fixed message words under $IV_{\mathrm{std}} = (A_0, B_0, C_0, D_0)$:
\begin{equation}
\label{eq:pad40-words}
\begin{aligned}
M_0 &= \rotr_3(B_0) - A_0 - \IF(B_0, C_0, D_0), & M_2 &= -C_0 - B_0, & M_3 &= -1 - 2B_0, \\
M_4 &= -1 - B_0, \quad M_6 = M_7 = M_{10} = M_{11} = 1, & M_8 &= 0, & M_{12} &= \rotr_3(c_{12}) + 1, \\
M_{14} &= 440, & M_{15} &= 0. & &
\end{aligned}
\end{equation}

\begin{theorem}[Single-Block 55-Byte Padded 40-Step Inversion]
\label{thm:pad40}
Let $T = (T_0, T_1, T_2, T_3)$ be any 128-bit target digest, set $(Q_{36}, Q_{37}, Q_{38}, Q_{39}) = (T_0 - A_0, T_3 - D_0, T_2 - C_0, T_1 - B_0)$, and peel steps $i = 39,\dots,24$ backward using~\eqref{eq:pad40-words} to obtain $(Q_{20}, Q_{21}, Q_{22}, Q_{23})$. For every $Q_{13} \in \mathbb{Z}/2^{32}\mathbb{Z}$ satisfying $(Q_{13} \wedge \neg c_{12}) = 0$:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item Set $Q_{15} := \rotl_{19}\bigl(-1 + \IF(Q_{14}, Q_{13}, c_{12})\bigr)$, evaluate steps $16,\dots,19$ forward from $(c_{12},\allowbreak Q_{13},\allowbreak Q_{14},\allowbreak Q_{15})$ using $(M_0, M_4, M_8, M_{12})$ to obtain $(Q_{16},\allowbreak Q_{17},\allowbreak Q_{18},\allowbreak Q_{19})$, and compute
  \[
  M_{13} := \rotr_{13}(Q_{23}) - Q_{19} - \MAJ(Q_{22}, Q_{21}, Q_{20}) - K_2.
  \]
  \item If $M_{13}[31..24] = \hex{0x80}$, extract
  \[
  M_{1+4k} := \rotr_{s_{20+k}}(Q_{20+k}) - Q_{16+k} - \MAJ(Q_{19+k}, Q_{18+k}, Q_{17+k}) - K_2 \qquad (k \in \{0,1,2\}),
  \]
  followed by $Q_9 := \rotr_7(Q_{13}) - c_{12} - M_{13}$, $Q_5 := \rotr_7(Q_9) + 1 - M_9$, and $Q_1 := \rotr_7(Q_5) + 1 - M_5$.
\end{enumerate}
Whenever $Q_1 = \rotl_7\!\bigl(D_0 + (B_0 \vee C_0) + M_1\bigr)$ (equivalently $\rotl_7(D_0 - 1 + M_1)$ since $B_0 \vee C_0 = -1$), the first 55 little-endian bytes of $(M_0,\dots,M_{13})$ form a valid 55-byte message whose 40-step RFC~1320 padded MD4 digest equals $T$.
\end{theorem}

\begin{proof}
Under~\eqref{eq:pad40-pins}, steps $2, 3, 4$ eliminate $Q_1$ since $\IF(Q_1, B_0, B_0) = B_0$, $\IF(0, Q_1, B_0) = B_0$, and $\IF(-1, 0, Q_1) = 0$; steps $6, 7, 8$ and $10, 11, 12$ eliminate $Q_5$ and $Q_9$ via $\IF(Q_{i-1},\allowbreak -1,\allowbreak -1) = -1$, $\IF(0,\allowbreak Q_{i-2},\allowbreak -1) = -1$, and $\IF(-1,\allowbreak 0,\allowbreak Q_{i-3}) = 0$, confirming every constant in~\eqref{eq:pad40-words}. At step~14 ($Q_{10}=0, Q_{11}=-1$), $(Q_{13} \wedge \neg c_{12}) = 0$ implies $\IF(Q_{13}, c_{12}, -1) = c_{12} \vee \neg Q_{13} = -1$, giving $\phi_{14} = \rotr_{11}(Q_{14}) - 0 - (-1) = 439 + 1 = 440 = M_{14}$. At step~15 ($Q_{11}=-1$), the formula for $Q_{15}$ forces $\phi_{15} = -1 - (-1) - 0 = 0 = M_{15}$. Steps $13, 9, 5$ determine $(Q_9, Q_5, Q_1)$ using $\IF(c_{12}, -1, 0) = c_{12}$ and $\IF(-1, -1, 0) = -1$, while step~1 holds iff $Q_1 = \rotl_7(D_0 + \IF(B_0, B_0, C_0) + M_1) = \rotl_7(D_0 + (B_0 \vee C_0) + M_1)$. Finally, steps 16--39 hold by forward evaluation, Column-1 extraction, and the 16-step backward peel, and $M_{13}[31..24]=\hex{0x80}$, $M_{14}=440$, $M_{15}=0$ match RFC~1320 padding of a 55-byte message bit-for-bit.
\end{proof}

\begin{remark}[Complexity]
\label{rem:pad40-cost}
Choosing masks $c_{12}$ with $\wt(\neg c_{12}) \le 4$ on bits 8--31 provides $12{,}951$ independent subspaces ($>2^{41.9}$ valid $Q_{13}$ values) while keeping bits 0--7 contiguous for SIMD lanes. Because $255/256$ of trials exit after $5.3$ step-equivalents ($Q_{15..19}$ and $M_{13}$), hitting both the 8-bit delimiter and 32-bit step-1 check costs $\approx 2^{40} \cdot (5.30 / 40) \approx 2^{37.08}$ 40-step equivalents in $<1\text{ KB}$ RAM.
\end{remark}

\subsection{Two-Block 119-Byte Padded MD4 at 45 Steps}
\label{sec:pad45}

\paragraph{Two ideas for padded 45-step inversion.}
For a two-block 119-byte message $M^{(1)} \| M^{(2)}$ ($8L = 952$), Block~2 must satisfy $M_{13}^{(2)}[31..24] = \hex{0x80}$, $M_{14}^{(2)} = 952$, and $M_{15}^{(2)} = 0$ at 45 steps. Two simple algebraic devices embed all three padding constraints into our Column-3 Round-1 schedule without increasing the degree-of-freedom budget:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item \emph{Single-bit shift on $Q_{13}$:} Replacing $Q_{13} = -1$ by $Q_{13} = \rotl_7(\hex{0x7fffffff}) = \hex{0xffffffbf}$ (clearing bit~6) changes step~13's word from $1$ to $\rotr_7(Q_{13}) + 2 = \hex{0x80000001}$, placing the $\hex{0x80}$ delimiter at byte~55 of Block~2 (overall byte~119, the MSB of little-endian $M_{13}^{(2)}$) automatically. Setting $Q_{14} = \rotl_{11}(951)$ simultaneously fixes $M_{14}^{(2)} = 952$ whenever bit~6 of $Q_{11}$ is $0$ ($50\%$ density).
  \item \emph{Equal-word chaining $D_1 = C_1$:} Constraining the intermediate chaining state after Block~1 to $CV_1(B_1) = (A_1, B_1, C_1, C_1)$ with fixed $(A_1, C_1)$ and free $B_1$ makes step~0 evaluate $\IF(B_1,\allowbreak C_1,\allowbreak C_1) = C_1$ independently of $B_1$. Thus $M_0^{(2)}, M_1^{(2)}, M_2^{(2)}$ are fixed constants before $B_1$ is chosen, leaving $B_1$ free to absorb step~44 ($B_1 = T_1 - Q_{44}$) after joining forward and backward arms at $Q_{27}$.
\end{enumerate}

\begin{theorem}[Two-Block 119-Byte Padded 45-Step Inversion]
\label{thm:pad45}
Let $T = (T_0, T_1, T_2, T_3)$ be any 128-bit target digest. In Block~2, fix outer words $(A_1, C_1) \in (\mathbb{Z}/2^{32}\mathbb{Z})^2$, set $CV_1(B_1) = (A_1, B_1, C_1, C_1)$ with $B_1$ free, and impose the twelve Round-1 pins
\begin{equation}
\label{eq:pad45-pins}
\begin{aligned}
Q_0 &= Q_4 = Q_8 = Q_{12} = 0, \qquad Q_1 = Q_2 = Q_5 = Q_6 = Q_9 = Q_{10} = -1, \\
Q_{13} &= \rotl_7(\hex{0x7fffffff}) = \hex{0xffffffbf}, \qquad Q_{14} = \rotl_{11}(951) = \hex{0x001db800},
\end{aligned}
\end{equation}
fixing thirteen constant message words in Block~2:
\begin{equation}
\label{eq:pad45-words}
\begin{aligned}
M_0^{(2)} &= -A_1 - C_1, \quad M_1^{(2)} = -1 - 2C_1, \quad M_2^{(2)} = -1 - C_1, \quad M_6^{(2)} = M_{10}^{(2)} = 0, \\
M_4^{(2)} &= M_5^{(2)} = M_8^{(2)} = M_9^{(2)} = M_{12}^{(2)} = 1, \quad M_{13}^{(2)} = \hex{0x80000001}, \quad M_{14}^{(2)} = 952, \quad M_{15}^{(2)} = 0.
\end{aligned}
\end{equation}
Set $(Q_{41}, Q_{42}, Q_{43}) := (T_0 - A_1,\; T_3 - C_1,\; T_2 - C_1)$ (all independent of $B_1$).
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Block-2 forward arm ($2^{31}$ states):} For each $Q_{11}^{\mathrm{fwd}} \in \mathbb{Z}/2^{32}\mathbb{Z}$ with $(Q_{11}^{\mathrm{fwd}} \wedge \hex{0x40}) = 0$, set $Q_{15} := \rotl_{19}\!\bigl(Q_{11}^{\mathrm{fwd}} + (Q_{14} \wedge Q_{13})\bigr)$ and evaluate steps $16,\dots,27$ forward from $(0, Q_{13}, Q_{14}, Q_{15})$ using~\eqref{eq:pad45-words} to obtain $(Q_{24},\allowbreak Q_{25},\allowbreak Q_{26},\allowbreak Q_{27}^{\mathrm{fwd}})$.
  \item \textbf{Block-2 backward arm ($2^{32}$ states):} For each $Q_{40} \in \mathbb{Z}/2^{32}\mathbb{Z}$, peel steps $43,\dots,32$ backward via~\eqref{eq:r3-peel} from $(Q_{40}, Q_{41}, Q_{42}, Q_{43})$ to $(Q_{28}, Q_{29}, Q_{30}, Q_{31})$, and peel step~31 ($M_{15}^{(2)} = 0$) to
  \[
  Q_{27}^{\mathrm{bwd}}(Q_{40}) := \rotr_{13}(Q_{31}) - \MAJ(Q_{30}, Q_{29}, Q_{28}) - K_2.
  \]
  \item \textbf{Block-2 closure and Phase-2 chaining:} For every match $Q_{27}^{\mathrm{fwd}}(Q_{11}^{\mathrm{fwd}}) = Q_{27}^{\mathrm{bwd}}(Q_{40})$, extract $(M_3^{(2)}, M_7^{(2)}, M_{11}^{(2)})$ from steps $28, 29, 30$, set $Q_{44} := \rotl_3\!\bigl(Q_{40} + (Q_{43} \oplus Q_{42} \oplus Q_{41}) + M_3^{(2)} + K_3\bigr)$ and $B_1 := T_1 - Q_{44}$, and compute $Q_3 = \rotl_{19}(B_1 - 1 + M_3^{(2)})$, $Q_7 = \rotl_{19}(Q_3 - 1 + M_7^{(2)})$, and $Q_{11} = \rotl_{19}(Q_7 - 1 + M_{11}^{(2)})$. If $Q_{11} = Q_{11}^{\mathrm{fwd}}$, Block~2 maps $CV_1(B_1) \to T$ at 45 steps under exact 119-byte RFC~1320 padding; inverting $IV_{\mathrm{std}} \to CV_1(B_1)$ via Theorem~\ref{thm:n45} (with Davies--Meyer feed-forward) yields Block~1 ($M^{(1)}$) and the complete 119-byte preimage.
\end{enumerate}
\end{theorem}

\begin{proof}
With $(Q_{-4}, Q_{-3}, Q_{-2}, Q_{-1}) = (A_1, C_1, C_1, B_1)$, steps $0, 1, 2$ cancel $B_1$ via $\IF(B_1,\allowbreak C_1,\allowbreak C_1) = C_1$, $\IF(0,\allowbreak B_1,\allowbreak C_1) = C_1$, and $\IF(-1, 0, B_1) = 0$. Steps 4--6 and 8--12 absorb $(Q_3, Q_7, Q_{11})$ by the same $\IF$-collapse mechanism as steps 8--12 of Table~\ref{tab:r1-schedule} (here $(Q_0, Q_1, Q_2) = (0, -1, -1)$ matches the $(0, -1, -1)$ pattern of steps 8--10). At step~13 ($Q_9 = Q_{10} = -1$, $Q_{12} = 0$), $\IF(0, Q_{11}, -1) = -1$ gives $\phi_{13} = \rotr_7(Q_{13}) - (-1) - (-1) = \hex{0x7fffffff} + 2 = \hex{0x80000001} = M_{13}^{(2)}$. At step~14 ($Q_{10} = -1, Q_{12} = 0$), $\neg Q_{13} = \hex{0x00000040}$ has only bit~6 set, so $Q_{11} = Q_{11}^{\mathrm{fwd}}$ (with bit~6 cleared) ensures $\IF(Q_{13}, 0, Q_{11}) = \neg Q_{13} \wedge Q_{11} = 0$ and $\phi_{14} = \rotr_{11}(Q_{14}) + 1 = 952 = M_{14}^{(2)}$. At step~15 ($Q_{12} = 0$), $\IF(Q_{14}, Q_{13}, 0) = Q_{14} \wedge Q_{13}$, so $Q_{11} = Q_{11}^{\mathrm{fwd}}$ gives $\phi_{15} = 0 = M_{15}^{(2)}$. Finally, $Q_{27}^{\mathrm{fwd}} = Q_{27}^{\mathrm{bwd}}$ closes step~31, steps 28--30 define $(M_3^{(2)}, M_7^{(2)}, M_{11}^{(2)})$, and $B_1 = T_1 - Q_{44}$ closes the Davies--Meyer feed-forward $(Q_{41}+A_1, Q_{44}+B_1, Q_{43}+C_1, Q_{42}+C_1) = T$.
\end{proof}

\begin{remark}[Two-Phase Complexity, Restart Factor, and 44-Step Variant]
\label{rem:pad45-cost}
In Phase~1 (Block~2), joining $2^{31}$ forward states ($6.25 \cdot 2^{32}$ step-equivalents) against $2^{32}$ backward states ($13.0 \cdot 2^{32}$ step-equivalents) yields $\approx 2^{31}$ matches at $Q_{27}$ ($16.0 \cdot 2^{32}$ match-verification step-equivalents) and $\mathrm{Poisson}(0.5)$ expected solutions per $(A_1, C_1)$ round. Amortized across $2.0$ expected rounds per solution, single-pass ($S=1$) Phase~1 costs $2.0 \times 35.25 \cdot 2^{32} = 70.5 \cdot 2^{32}$ step-equivalents ($\approx 2^{32.65}$ 45-step equivalents), and Phase~2 (Block~1) invokes Theorem~\ref{thm:n45} once ($2^{32.31}$ equivalents), totaling $\approx 2.81 \cdot 2^{32} \approx 2^{33.49}$ amortized single-pass equivalents. Accounting for geometric outer-round restarts---since each $(A_1, C_1)$ round succeeds with probability $1 - e^{-0.5} \approx 39.35\%$, requiring $1/(1 - e^{-0.5}) \approx 2.5415$ expected outer rounds until first hit---streaming backward lookup in Phase~1 expects $(2.5415 \times 6.25 + 2.0 \times 29.0) = 73.88 \cdot 2^{32}$ step-equivalents ($\approx 2^{32.72}$, or $\approx 2^{33.61}$ combined with streaming Phase~2), while full two-slab batch sorting per round costs $2.5415 \times 35.25 \cdot 2^{32} \approx 2^{32.99}$ for Phase~1 ($\approx 2^{33.98}$ combined with batch Phase~2). Using $S = 16$ prefix slices ($b = 4$) bounds the two-slab bare payload to $4.29\text{ GB}$ ($4.0\text{ GiB}$), corresponding to $5.0\text{ GB}$ measured peak RSS across both phases, at amortized re-streamed work $\bigl((2.0(19.25\,S + 16.0) + (25.75\,S + 30.0))/45\bigr)\cdot 2^{32} \approx 2^{36.60}$ equivalents ($322.35\text{ s}$ median). At $N = 44$, step~44 is absent: fixing $(Q_{40}, Q_{41}, Q_{42}) = (T_0 - A_1, T_3 - C_1, T_2 - C_1)$ and sweeping $Q_{43} = T_1 - B_1$ backward through steps $43 \to 31$ preserves the $6.25 + 13.0$ forward/backward cost per Phase-1 round while saving step~44 during match verification ($15.5 \cdot 2^{32}$, total $34.75 \cdot 2^{32}$ per round). Pairing $2.0 \times 34.75 = 69.5 \cdot 2^{32}$ amortized Phase-1 step-equivalents with Theorem~\ref{thm:n44} ($18.0 \cdot 2^{32}$ step-equivalents, $O(1)$-memory Phase~2) totals $(87.5/44)\cdot 2^{32} \approx 2^{32.99}$ amortized single-pass equivalents ($2^{33.05}$ streaming / $2^{33.27}$ batch to first hit; $2^{35.92}$ amortized at $S=16$ and $5.0\text{ GB}$ RSS, $264.00\text{ s}$ median; Table~\ref{tab:main}).
\end{remark}

\section{Implementation, Verification, and Concrete Test Vectors}
\label{sec:eval}

We implemented Theorems~\ref{thm:n39}--\ref{thm:pad45} in standalone C11 using POSIX threads and 4-lane ARM64 NEON intrinsics (\texttt{solver\_n36\_39.c}, \texttt{md4\_g44w.c}, \texttt{md4\_g45w.c}, \texttt{md4\_1blk\_\allowbreak padded\_\allowbreak n40.c}, and \texttt{md4\_\allowbreak padded\_\allowbreak n45.c}), compiled with Apple \texttt{clang 21.0.0} (\texttt{-O3 -std=c11 -pthread}), and ran all benchmarks locally on an Apple M1 Max laptop CPU (8 threads).\footnote{Public C11 solvers (\texttt{families/\allowbreak md4/\allowbreak solver/}), zero-dependency verification scripts, and preimage records: \url{https://github.com/aimbit-ni/step-reduced-hash-preimages} (commit \texttt{078cad4e}; archived standalone MD4 snapshot at \url{https://github.com/aimbit-ni/md4-step-reduced-preimages}, commit \texttt{a6e682a8}). Stock Lean~4 formalization (\texttt{MD4Preimage}, 174 kernel-checked theorems): \url{https://github.com/aimbit-ni/math/tree/main/entries/md4-preimage-theorems} (commit \texttt{849c57a}).}

To avoid target cherry-picking, every solver was tested on the same five pre-committed 128-bit digests $T^{(k)}$, taken as the first 16 bytes of $\mathrm{SHA\text{-}256}(\text{\texttt{"iacr-2026-bench-}}k\text{\texttt{"}})$ ($k \in \{0,1,2,3,4\}$):
\begin{align*}
T^{(0)} &= \hex{d69c6752db9556be98aa62101f8afa37}, & T^{(1)} &= \hex{3985d84f9acdbb102fb96f4383b08dc3}, \\
T^{(2)} &= \hex{dc7cb2b031bdf7f3a8ff68c7c21b830e}, & T^{(3)} &= \hex{e313fc0bcf53be19e4dff8c09dc8a612}, \\
T^{(4)} &= \hex{68f1fd7c8c0e38abffff3fe1bb47f79b}. & &
\end{align*}
Every recovered preimage $x$ was checked in a fresh process by an independent Python~3 reference verifier validated at 48 steps against all seven RFC~1320~\cite[Appendix~A.5]{rfc1320} test vectors (and cross-checked against OpenSSL's legacy MD4 provider), enforcing $\mathrm{MD4}_N(x) = T^{(k)}$ alongside three negative controls: $\mathrm{MD4}_{N-1}(x) \neq T^{(k)}$, $\mathrm{MD4}_{N+1}(x) \neq T^{(k)}$, and a 1-bit input flip ($\mathrm{MD4}_N(x') \neq T^{(k)}$ after flipping bit~0 of byte~0). Furthermore, we formalized the RFC~1320 specification (with all seven Appendix~A.5 vectors), Theorems~\ref{thm:n39}--\ref{thm:pad45}, and all six $T^{(0)}$ witnesses in stock Lean~4 (\texttt{v4.37.1}, 174 theorems, zero \texttt{sorry}, standard axioms only). For exact scope transparency: in Theorem~\ref{thm:n45}, \texttt{thm3\_\allowbreak n45\_\allowbreak step28\_\allowbreak mitm\_\allowbreak iff} proves the full step-15 bi-implication conditioned on the step-28 join via the forward lemma \texttt{phiJoin\_\allowbreak to\_\allowbreak phi28} (whose converse is an immediate rearrangement of~\eqref{eq:md4-inv}), and \texttt{section7\_\allowbreak T0\_\allowbreak all\_\allowbreak six\_\allowbreak witnesses\_\allowbreak verified} checks all six $T^{(0)}$ preimages in the Lean kernel together with $N \pm 1$ negative controls for five of the six (the $N \pm 1$ and 1-bit-flip negative controls for the sixth, 44-step DM, as well as all 20 Table~\ref{tab:witnesses} witnesses are checked in \texttt{anc/\allowbreak verify\_\allowbreak paper1\_\allowbreak md4.py}). For self-contained archival reproducibility, the standalone zero-dependency verification script (\texttt{anc/verify\_paper1\_md4.py}), structured provenance manifest (\texttt{anc/provenance.json}), and full stock Lean~4 sources (\texttt{anc/lean/}) are bundled directly as ancillary files in the Hexagon source archive alongside the public GitHub repositories.

Measured runtimes across $T^{(0)}\dots T^{(4)}$ appear in Table~\ref{tab:main} ($S = 8$ slices / $9.9\text{ GB}$ RAM for 45-step compression; $S = 16$ slices / $5.0\text{ GB}$ RAM for 45-step 2-block padded). On an expanded 20-target uniform random replication set at 39 steps (without feed-forward), Theorem~\ref{thm:n39} solved $20/20$ ($100\%$) in $4.56\text{ s}$ median ($5.96\text{ s}$ mean, $28.55\text{ s}$ max). At 45 steps under Davies--Meyer feed-forward, Theorem~\ref{thm:n45} likewise recovered verified preimages (e.g., digest \texttt{70e7ffe80d58d980\allowbreak 56a743a82721fb28} with witness $(Q_{14}, M_3, Q_{15}) = (\hex{0x13579bdf},\allowbreak \hex{0x4aa0adbd},\allowbreak \hex{0xd360e2e7})$).

\subsection{Concrete Witnesses and Preimage Byte Strings}
Table~\ref{tab:witnesses} lists the internal register witnesses across $T^{(0)}\dots T^{(4)}$; substituting any tuple into Theorems~\ref{thm:n44}--\ref{thm:pad45} deterministically reconstructs the full preimage in $O(1)$ operations.

\begin{table}[!htbp]
\centering
\caption{Verified internal register witnesses across targets $T^{(0)}\dots T^{(4)}$ under $IV_{\mathrm{std}}$. Substituting each tuple into the corresponding theorem reconstructs the exact preimage without search.}
\label{tab:witnesses}
\scriptsize
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}clll@{}}
\toprule
\textbf{Tgt.} & \textbf{44-Step no-FF $(Q_{14}, Q_{15})$} & \textbf{45-Step no-FF $(Q_{14}, M_3, Q_{15})$} & \textbf{40-Step 55 B Pad $(c_{12}, Q_{13})$} \\
\midrule
$T^{(0)}$ & \hex{15c98649,9338d75f} (3.73\,s) & \hex{b18f1598,22b36996,6b935b79} (209.05\,s) & \hex{deffdfff,4e2fdc79} (297.78\,s) \\
$T^{(1)}$ & \hex{aa2d446e,cb18f6bc} (0.12\,s) & \hex{13579bdf,6a73c897,ae9c8a73} (83.67\,s)  & \hex{3fffffff,1bc3f3b0} (59.03\,s) \\
$T^{(2)}$ & \hex{dcd67126,f0c1abdc} (2.70\,s) & \hex{13579bdf,39b37fc3,e1f536a1} (68.99\,s)  & \hex{fdbffaff,90b46aee} (11.49\,s) \\
$T^{(3)}$ & \hex{3328cf51,8a11523d} (1.42\,s) & \hex{4fc68f51,f3c5ebd5,ecfe4add} (411.06\,s) & \hex{efffbfff,47d8ab1b} (142.49\,s) \\
$T^{(4)}$ & \hex{d8d5cf09,5824b582} (0.28\,s) & \hex{13579bdf,ef65ce10,d4c6aac6} (104.48\,s) & \hex{deffeeff,48fa823f} (197.19\,s) \\
\midrule
\textbf{Tgt.} & \textbf{45-Step Pad $(A_1, B_1, C_1\!=\!D_1)$} & \textbf{Blk-1 $(Q_{14}, M_3, Q_{15})$} & \textbf{Blk-2 $(Q_{11}^{\mathrm{fwd}}, Q_{40})$ (Time)} \\
\midrule
$T^{(0)}$ & \hex{9f5abf20,df889625,84c88503} & \hex{4fc68f51,0beb85b8,a61f7c1d} & \hex{f27f5dbe,35ab675d} (533.90\,s) \\
$T^{(1)}$ & \hex{01234567,b0290179,fedcba98} & \hex{13579bdf,d5abc77e,7da5afdf} & \hex{e6bc8e1c,82dde15a} (122.16\,s) \\
$T^{(2)}$ & \hex{01234567,bf41526e,fedcba98} & \hex{b18f1598,a75828f6,d9456572} & \hex{e7957f3a,afd6df1c} (322.35\,s) \\
$T^{(3)}$ & \hex{dbc9b292,98d4b416,90a019d9} & \hex{b18f1598,fa478dba,cded5d45} & \hex{1d2d9eb6,32699972} (571.55\,s) \\
$T^{(4)}$ & \hex{9f5abf20,dfd34091,84c88503} & \hex{13579bdf,43dccb22,0c765ebb} & \hex{f66b7b16,62d4a87f} (179.85\,s) \\
\bottomrule
\end{tabular*}
\end{table}

For direct copy-paste verification against any standalone step-reduced RFC~1320 MD4 implementation, the explicit little-endian hex preimage byte strings for benchmark target $T^{(0)}$ across all six headline settings are:
\begin{itemize}[leftmargin=1.5em,itemsep=0.5pt]
  \item \textbf{39/48 unpadded compression} (64 bytes, without feed-forward, Thm.~\ref{thm:n39}, witness $c=\hex{0x89025cc1}$, $Q_{31}=\hex{0xb4734ca0}$, $Q_{13}=\hex{0x89fdfa47}$, $Q_{15}=\hex{0xdf2657c7}$):\\*
  {\footnotesize\texttt{16c468887d1899c47d1899c47d1899c43f40a58ccbdfc09fcbdfc09fcbdfc09f}\\*
  \texttt{05cc03cb134e3df4134e3df4134e3df4cbc8e61d96375302ac9289265735cdab}}

  \item \textbf{44/48 unpadded compression} (64 bytes, without feed-forward, Thm.~\ref{thm:n44}):\\
  {\footnotesize\texttt{000000000100000079777777c77aeae701000000ffffffffffffffff016f2f74}\\
  \texttt{01000000010000000000000089115d35010000000100000031b922c9cc9055cd}}

  \item \textbf{44/48 unpadded compression} (64 bytes, with feed-forward, Thm.~\ref{thm:n44}, witness $Q_{14}=\hex{0x53f26dbc}$, $Q_{15}=\hex{0xf97705aa}$):\\
  {\footnotesize\texttt{000000000100000079777777cc7e3eea01000000ffffffffffffffff2d31c320}\\
  \texttt{010000000100000000000000ecf24af801000000010000004e7e8ab7becbea1a}}

  \item \textbf{45/48 unpadded compression} (64 bytes, without feed-forward, Thm.~\ref{thm:n45}):\\
  {\footnotesize\texttt{0000000001000000797777779669b32201000000ffffffffffffffff631c972c}\\
  \texttt{0100000001000000000000002c43a0f50100000001000000e33116b323509c3e}}

  \item \textbf{40/48 single-block RFC~1320 padded hash} (55 raw message bytes; RFC~1320 appends \texttt{80b801000000000000}, Thm.~\ref{thm:pad40}):\\
  {\footnotesize\texttt{72b5f93d0e22535b79777777eda8642076543210e094819e0100000001000000}\\
  \texttt{000000005d8bbbc2010000000100000000fcdffb89b931}}

  \item \textbf{45/48 two-block RFC~1320 padded hash} (119 raw message bytes; RFC~1320 appends \texttt{80b803000000000000}, Thm.~\ref{thm:pad45}):\\
  {\footnotesize\texttt{000000000100000079777777b885eb0b01000000ffffffffffffffffc8786a4b}\\
  \texttt{010000000100000000000000009bdc060100000001000000d2f829ea584a2f6b}\\
  \texttt{ddbbdcdbf9f56ef6fc7a377bb96fafab010000000100000000000000b1e2566f}\\
  \texttt{01000000010000000000000037ec320801000000010000}}
\end{itemize}

\section*{Acknowledgments and Disclosures}

\paragraph{Methodology, Provenance, and AI Usage Disclosure.}
Nikolaos Ioannidis (Independent Researcher) is the sole listed human author/contributor, who set the research objectives, directed multiple Coding Agents across iterative sessions (without per-artifact model logging) used for algebraic subspace exploration, literature search and BibTeX drafting, portable C11/ARM64 NEON solver and Python~3 verifier implementation, Lean~4 proof scripting, and manuscript drafting, executed the local verification pipelines, and takes responsibility for depositing this work; the manuscript text and derivations were produced primarily with Coding Agents (Hexagon text-origin: \texttt{no-human-author-claimed}). All cited bibliographic entries and quantitative prior-art references were cross-checked against Crossref DOIs and primary conference or journal proceedings, while comprehensive coverage of uncited prior work awaits independent human review. Minimal human understanding: as of this version, no part of the mathematical proofs or derivations has been checked and understood line-by-line by a human (\emph{Human understanding: no parts}). What is mechanically verified comprises three independent computational layers: (i)~174 kernel-checked stock Lean~4 theorems (\texttt{v4.37.1}, zero \texttt{sorry}, zero \texttt{bv\_decide} or \texttt{native\_decide}, axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}; bundled in \texttt{anc/\allowbreak lean/} and archived in \texttt{aimbit-ni/\allowbreak math}, commit \texttt{849c57a}), (ii) fresh-process execution of the bundled zero-dependency Python~3 verifier (\texttt{anc/\allowbreak verify\_\allowbreak paper1\_\allowbreak md4.py}) parsing \texttt{main.tex} directly against all seven RFC~1320 Appendix~A.5 test vectors, Theorem~\ref{thm:n39}--\ref{thm:pad45} complexity ratios, and all $N-1$, $N+1$, and 1-bit-flip negative controls (including 44-step DM), and (iii)~local Apple M1 Max CPU benchmark runs (8 threads, zero GPU) of the standalone C11 solvers (hosted in \texttt{aimbit-ni/\allowbreak step-\allowbreak reduced-\allowbreak hash-\allowbreak preimages}, commit \texttt{078cad4e}, \texttt{families/\allowbreak md4/\allowbreak solver/}; archived MD4 snapshot \texttt{aimbit-ni/\allowbreak md4-\allowbreak step-\allowbreak reduced-\allowbreak preimages}, commit \texttt{a6e682a8}) recovering concrete preimages for all five pre-committed targets. By contrast, the exact correspondence between the paper prose and the Lean~4 definitions, human line-by-line comprehension of the mathematical derivations, and the standard uniform closing-residual heuristic underlying expected search complexities (Section~\ref{sec:intro}) have not been verified by a human and await independent human review. All practical attacks stop at 45/48 steps and do not affect full 48-step MD4 security.

\paragraph{Conflict of Interest Statement.}
The author declares no competing financial interests and no external funding.

{\small
\bibliographystyle{plain}
\bibliography{refs}
}

\end{document}